\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=.72in,columnsep=.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{bracketleftBig}{005B}
  \pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftBigg}{005B}
  \pdfglyphtounicode{bracketrightBigg}{005D}
\fi
\usepackage{microtype,xcolor,tikz,balance}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={What the first particle pairs reveal about a bent Fermi band},pdfauthor={Mark Gladden},pdfsubject={C181 original narrow v0.5, private Ultra final Pass B}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\TV}{TV}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\iu}{\mathrm i}
\newcommand{\ph}{\varphi}

\title{What the first particle pairs reveal about a bent Fermi band}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{20 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can spatial particle pairs reveal a momentum-band deformation that leaves every vertical section equally wide? We consider a planar ideal Fermi gas conditioned to underfill an exponentially elongated wedge. In the first $m=\lceil\log R\rceil$ fixed-width bins containing exactly two particles, the standardized marks approach a product law. Each factor has density proportional to one minus the Fourier intensity of the band centerline's graph, relative to a known reference law. With calibrated coordinates this law determines the odd part of every Lipschitz centerline and recovers an anchored convex centerline from the edge of its graph-difference set. Two strictly convex examples have identical longitudinal records at every size yet different oriented pair marks. A nonconstant even bend has exactly unobservable sign, while its presence can be detected at momentum displacement of order $R^{-1/2}m^{-1/3}$ from standardized marks. At this scale the marked testing problem reduces to a Poisson experiment in the ratio of longitudinal and absolute transverse separations. The transverse measurement increases effective exposure by $2\sqrt{2/\pi}$. The cubic law at a quadratic intensity zero is known in optical source discrimination. Here the random transverse distance controls the filling of the exclusion node. At the cubic boundary, known even shapes of equal variance are indistinguishable from the standardized marks. For an explicit variance-matched pair on the same detector at the same exact quota, the bend scale for discriminating shape from marks with bin indices discarded is $m^{-1/4}$. Coarse longitudinal readout also changes the detection scale. The statistical lower bounds concern the specified marks. Clock data and finite-size acquisition costs require separate treatment.
\end{abstract}\vspace{1.1em}]
\section{Introduction}
A position measurement of a homogeneous zero-temperature Fermi gas records the exchange hole through the squared modulus of a Fourier kernel. This principle also underlies the relation between second-order coherence and image reconstruction. Pair correlations of Fermi-sphere processes and phase retrieval from convex-body covariograms provide familiar examples~\cite{torquato,bianchi}. A detector need not report enough near-coincident particles to resolve the geometry responsible for the exchange hole. In the following experiment the choice of which pairs to keep determines the measure whose Fourier intensity is visible.

Consider a filled momentum rectangle. Displace the center of each vertical section by $g(t)/\sqrt R$ at horizontal momentum $t$. All vertical widths and the mean spatial density stay fixed. Scan a long triangular detector from its vertex, keeping the first few bins with two particles after selecting a subtypical total count. Near the first such bins a single transverse concentration mode dominates. Its position width grows like $\sqrt R$, so its two sampled positions retain an order-one phase difference from the shrinking bend. The resulting signal probes the graph carrying the horizontal momentum measure. A convex centerline can be recovered from a single boundary of the support of its autocorrelation. The result concerns exact law identification and consistency. A numerical inverse with a useful finite-noise accuracy would require further control.

A second question is how quickly an even bend can be made small before it disappears. Its sign is lost by an exact symmetry even if the whole image is retained. Its magnitude fills the quadratic zero of the pair density. Darekar et al.\ derived the local comparison of $t^2$ and $t^2+\theta^2/4$ for optical direct imaging, including the cubic Bhattacharyya distance at an amplitude zero and a sinc example~\cite[Sec.~IV, Eqs.~(19)--(21), (26); Sec.~V, Eq.~(28)]{darekar}. Pa\'ur et al.\ previously related optical intensity zeros to separation sensitivity~\cite{paur}. For a Gaussian point spread function, Lu et al.\ computed the quartic direct-imaging exponent~\cite[Table~I]{lu}. Here the depth of filling varies with the transverse separation of each pair. That dependence yields a sufficient one-dimensional Poisson statistic, a computable gain over longitudinal differences alone, and a distinction between detecting bending and identifying its shape.

\section{The gas and the observable}
Let $p,r,\ell>0$ be fixed. The occupied momenta and the counting window are
\begin{align}
 F_{g,R}&=\{(t,\eta): |t|\le p,\ |\eta-g(t)/\sqrt R|\le r\},\nonumber\\
 W&=\{(x,y):0\le x\le RT,\ |y|\le x/T\}.
 \label{eq:setup}
\end{align}
Here $g$ is bounded and Lipschitz on $[-p,p]$. The spatial point process has $n$-point densities $\det[K(z_i,z_j)]$, with Fourier projection kernel $K(z,z')=(2\pi)^{-2}\int_{F_{g,R}}e^{\iu\xi\cdot(z-z')}\dd\xi$~\cite{soshnikov}. The gas fills the plane. The wedge is a detector. Its area is $TR^2$, and the unconditioned number density is $pr/\pi^2$.

Condition on exactly $k$ particles in $W$ along a sequence with
\begin{equation}
 \frac{k}{TR^2}\to q\in(0,pr/\pi^2),\qquad
 \frac{\log T}{R}\to\gamma\in(0,u).
 \label{eq:regime}
\end{equation}
The field $u$ is determined by the rectangular undercount at density $q$ (Appendix~\ref{app:transfer}). For each hypothesis, use that model's exact count tilt $H=e^{-Ru_R}$ matching the expectation to $k$. This tilt multiplies a configuration weight by $H^{N(W)}$. Conditioning again on $N(W)=k$ removes the scalar weight. Thus $u_R$, and the associated finite $b$ and $\kappa_b$ below, can differ between models even when the limiting calibration agrees. Define
\begin{equation}
 b=\frac{2Ru_R-\log T}{4r},\quad
 \beta=\frac{2u-\gamma}{4r},\quad \kappa_s=\sqrt{\frac{s}{rR}} .
 \label{eq:b}
\end{equation}
Then $b/R\to\beta>0$ and $\kappa_b\to\kappa_*:=\sqrt{\beta/r}$. The field can approach its limit too slowly to replace $b$ by $R\beta$ in the physical clock.

Partition the longitudinal direction into bins of length $\ell$, beginning at $x=0$. For a bin whose right endpoint is $Tv$, label its two particles uniformly at random and set
\begin{align*}
 S_i&=(x_i-x_{\rm left})/\ell, &Y_i&=y_i\sqrt{r/v},\\
 U&=\ell(S_1-S_2), &D&=Y_1-Y_2.
\end{align*}
All decisions below are invariant under simultaneous reversal of both differences. Under the reference measure $\nu$, the four variables $S_i,Y_i$ are independent, $S_i$ are uniform on $[0,1]$ and $Y_i\sim N(0,1/2)$. The difference marginal $\nu_\Delta$ has density $L(a)\ph(d)$, where $L(a)=(1-|a|/\ell)_+/\ell$ and $\ph$ is the standard normal density.

\section{The marked pair front}
For $P$ uniform on $[-p,p]$, define
\begin{align}
 \Phi_g(a,w)&=\E e^{\iu(Pa+g(P)w)},&
 N_g(a,w)&=1-|\Phi_g(a,w)|^2,\nonumber\\
 Z_g(\kappa)&=\E_\nu N_g(U,\kappa D),&
 \frac{\dd M_{g,\kappa}}{\dd\nu}
 &=\frac{N_g(U,\kappa D)}{Z_g(\kappa)} .
 \label{eq:mark}
\end{align}
The weights are nonnegative. On $w=0$ the numerator is $1-\sinc^2(pa)$, with $\sinc x=\sin(x)/x$. Continuity on a strip away from $a=0$ gives $Z_g(\kappa)>0$.

\begin{theorem}[First marked bins]\label{thm:front}
Under \eqref{eq:setup}--\eqref{eq:regime}, let $m=\lceil\log R\rceil$. With probability tending to one at least $m$ exact-two bins occur. The joint law of their first $m$ indices and standardized marks is within $o(1)$ in total variation of a law on the discrete indices times $M_{g,\kappa_b}^{\otimes m}$. The index law may depend on $g$. For each bounded $z$-interval the marked locations converge weakly to a Poisson process with intensity $e^z\dd z\,M_{g,\kappa_*}$, where $z=4r(v-d_0)$ and
\begin{align}
 A_g(s)&=\frac{(p\ell/\pi)^2Z_g(\kappa_s)}{128\pi r^2\ell s},
 &d_0&=b-\frac{\log A_g(b)}{4r}.\label{eq:clock}
\end{align}
\end{theorem}
The four standardized positions together with each bin's index invert the coordinate change, using that bin's own $v$. The compressed differences $U,D$ are sufficient for an ideal product mark but cannot determine the two midpoints. For the growing stopped sample, retain the discrete physical index law and the model's finite $\kappa_b$; mere convergence $\kappa_b\to\kappa_*$ gives no rate for replacing it in total variation. If fewer than $m$ pairs are found, use one fixed failure record in both comparisons, with asymptotically vanishing mass. The bounded-interval weak Poisson limit instead uses the continuous coordinate $z$ and the model's own centering $d_0$. Neither assertion compares the index laws of different models.

For the statistical applications, the stopped-product error applies along $g_R=\lambda_R e$ for any fixed bounded Lipschitz profile $e$ and bounded amplitudes, and separately for a second fixed profile or the flat band. Appendix~\ref{app:transfer} specifies the uniform estimates. This does not vary the detector design or require a rate of approach of an individual calibration to its limit.

The factor producing \eqref{eq:mark} is already visible in an infinite strip $|y|\le s$. After Fourier transformation in $x$, each transverse concentration problem is the same sine operator conjugated by the phase $e^{\iu g(t)y/\sqrt R}$. At the first-pair front its ground mode dominates. The exchange term in the two-point determinant then gives $1-|\Phi_g|^2$. Appendix~\ref{app:transfer} supplies the finite-wedge, exact-count and stopping steps needed before interpreting this density as data.

\section{Which centerlines can be recovered?}
Write $V_g=|\Phi_g|^2$. Momentum translation changes $K$ by a diagonal unitary gauge, and central momentum inversion conjugates it. Both operations preserve all principal determinants. Projection onto a coordinate marginalizes the correlation functions~\cite[Lemma~2.1]{mazoyer}. Complete longitudinal-law equality below follows from a symmetry of the process and its counting window. In particular $g(t)$ and $-g(-t)+c$ give identical complete spatial laws before and after conditioning. For every even $g$ the sign of its amplitude is therefore inaccessible at every finite $R,T,k$ for which the conditioning event has positive probability.

\begin{theorem}[Graph inverse]\label{thm:inverse}
For known $p$, $\ell$ and $\kappa>0$, the limiting mark law determines the odd part of any bounded Lipschitz centerline. Within the convex class it determines $g-g(-p)$ on $[-p,p]$.
\end{theorem}
\begin{proof}
Since $L\ph>0$ on the open difference strip, the law determines a continuous representative of $N_g/Z_g$ throughout it. Evaluating this representative at $(a,0)$, $0<|a|<\ell$, fixes the normalization from $1-\sinc^2(pa)$. Direct differentiation gives
\begin{equation}
 \partial_w V_g(a,0)=-2\sinc(pa)\,\E[g(P)\sin(aP)] .
 \label{eq:odd}
\end{equation}
The sine transform on the right is entire in $a$, so any open subinterval avoiding sinc zeros determines it everywhere. Fourier uniqueness gives the odd part of $g$.

Let $\mu$ be the law of $(P,g(P))$. For real $w$, $\Phi_g(a,w)\Phi_g(-a,-w)$ extends to an entire function of $a$. Continuing the measured strip determines the Fourier transform of $\mu*\check\mu$ on $\R^2$, with $\check\mu$ the reflected measure. The support is $\Gamma_g-\Gamma_g$, where $\Gamma_g$ is the compact graph. Indeed each neighborhood of an image point under the continuous difference map has a preimage of positive product measure in the parameter square. For $0\le v\le2p$ its lower edge is
\begin{equation}
 \min_{-p\le t\le p-v}[g(t+v)-g(t)]
       =g(-p+v)-g(-p). \label{eq:edge}
\end{equation}
Convexity makes fixed-length increments nondecreasing in their starting point, including across linear segments. This proves recovery throughout the interval.
\end{proof}
Bianchi, Gardner and Kiderlen treat Fourier magnitudes of convex-body indicators and noisy covariogram data~\cite{bianchi}. Averkov and Bianchi proved planar convex-body identification up to translation and point reflection~\cite[Theorem~1.1]{averkov}. Equation~\eqref{eq:edge} concerns the autocorrelation of horizontal measure on a graph. Its chord-increment formula also applies when the band with that convex centerline is itself nonconvex. A concave prior selects the upper edge. The exact inversion ambiguity connects the two classes.

For a fixed Lipschitz bound, anchored convex curves form a compact class in uniform norm. The map to $M_{g,\kappa}$ is continuous in total variation by dominated convergence and the uniform lower bound on $Z$. Its injection into the weak topology of probabilities thus has a continuous inverse on its image. The empirical measure of the $m$ standardized marks converges weakly in probability to $M_{g,\kappa_*}$ by Theorem~\ref{thm:front} and the triangular-array law of large numbers. A minimum bounded-Lipschitz-distance fit on increasingly fine finite nets is sup-norm consistent for each fixed curve. A consistent calibration estimate is $\sqrt{v_{\rm first}/(rR)}$ when $r$ is known. This argument provides no practical rate for analytic continuation.

\subsection{Two convex bends with identical longitudinal data}
For $p=1$, $0<\epsilon<1/3$, take
\begin{equation}
 g_\pm(t)=t^2-\tfrac13\ \pm\epsilon(t^3-3t/5).
 \label{eq:mirror}
\end{equation}
The curves in Fig.~\ref{fig:mirror}A are both strictly convex and centered. They have the same vertical widths and the same distribution of $g(P)$, since $g_-(t)=g_+(-t)$. Their regression slopes against $P$ vanish by $\E P^4=3\E P^2/5$. Reflection in physical $y$ sends $g_+$ to $-g_+$. Central inversion of that momentum band conjugates its Fourier kernel, leaving its entire determinantal law unchanged and taking the centerline to $g_+(-t)=g_-$. The physical reflection preserves the wedge, its exact-count event and all longitudinal coordinates. Hence the entire longitudinal record, including every count and stopping index in the wedge, has exactly the same finite law.

The oriented pair marks retain a difference. With an independent $P'$, write $\Delta P=P-P'$ and $\Delta g=g(P)-g(P')$. The derivative at the origin is
\begin{equation}
 \partial_a^3\partial_w V_{g_\pm}(0,0)=\E[(\Delta P)^3\Delta g_\pm]
 =\pm 8\epsilon/175.
\end{equation}
Odd total orders vanish and all quadratic terms match. The signed contrast $S=N_{g_+}-N_{g_-}$ changes sign on reversing just the transverse direction. With common normalizer $Z$, its expectation under the plus model is $\E_\nu S(U,\kappa D)^2/(2Z)>0$ and changes sign in the minus model. Averaging it over the first $m$ pairs consistently distinguishes these fixed alternatives. Deterministic quadrature at $\ell=4$, $\kappa=1$, $\epsilon=0.3$ gives optimal equal-prior success of only $0.5051$ for a single limiting pair. Figure~\ref{fig:mirror}B shows the signed contrast at one transverse separation. As a finite check, a separate full-window quadrature for $R=3$, $T=6$, $k=3$, $p=r=1$ and $\ell=3$ resolves the first four bins. The probability of a double in that scan is about $0.08842$ in both models. The conditional mean of the smooth contrast on such a double is approximately $+8.77\times10^{-5}$ and $-8.77\times10^{-5}$, respectively. These finite quadratures check the parity and the small signal. Convergence rates at large aspect remain unknown.
\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figures/mirror_matplotlib.pdf}
\caption{Matched convex curves at $\epsilon=0.3$ and $p=1$ have the same longitudinal record. The second panel plots the difference of the unnormalized pair weights at transverse phase coordinate $w=1$ across the observable range for $\ell=4$. Its sign reverses at $w=-1$. The common normalizer and reference difference density are omitted.}\label{fig:mirror}
\end{figure}

\section{Detecting an even bend}
Set $g=\lambda e$, where $e$ is known, even, Lipschitz and nonconstant. Compare the two simple hypotheses, $\lambda=0$ and a specified nonzero bend magnitude, in the calibrated ideal mark model. Physical standardization uses the bin's observed geometry, while the approximation retains each model's finite calibration. For one ideal difference mark define
\[
 f_{\lambda,\kappa}(a,d)=\frac{N_{\lambda e}(a,\kappa d)}{Z_{\lambda e}(\kappa)}
\]
relative to $\nu_\Delta$, and write $f_0(a,d)=[1-\sinc^2(pa)]/Z_0$ for the straight mark. Here $A=\Var P=p^2/3$, $B=\Var e(P)>0$ and $Z_0=\int L(a)[1-\sinc^2(pa)]\dd a$. Use $H^2(f_0,f)=1-\int\sqrt{f_0 f}\,\dd\nu_\Delta$. In the physical test we keep $U,D$ after standardizing each stopped pair using its observed bin halfwidth, then discard the bin indices.

\begin{theorem}[Presence boundary and limiting risk]\label{thm:node}
For the ideal single-mark densities, as nonzero $\lambda\to0$ and $\kappa\to\kappa_*>0$,
\begin{equation}
 H^2(f_0,f_{\lambda,\kappa})\sim C|\lambda|^3,\qquad
 C=\frac{2\kappa_*^3 B^{3/2}\E|D|^3}{3\ell Z_0\sqrt A}.
 \label{eq:C}
\end{equation}
Theorem~\ref{thm:front} transfers the product-test limits to the $m$ standardized physical marks in total variation. Optimal equal-prior success tends to $1/2$ if $m|\lambda|^3\to0$ and to $1$ if $m|\lambda|^3\to\infty$. At $\lambda\sim h m^{-1/3}$, $h\ne0$, the limiting binary risk equals that of Poisson processes on $\R$ with intensities $\tau t^2\dd t$ and $\tau(t^2+1)\dd t$, where
\begin{equation}
 t=\frac{\sqrt A\,m^{1/3}U}{|h|\kappa_*\sqrt B\,|D|},
 \qquad \tau=\frac{|h|^3\kappa_*^3 B^{3/2}\E|D|^3}{\ell Z_0\sqrt A}.
 \label{eq:tau}
\end{equation}
Observing $U$ alone gives the same limiting pair of intensity families with exposure $\tau/\E|D|^3$.
\end{theorem}
In physical momentum units the boundary displacement is of order $R^{-1/2}(\log R)^{-1/3}$ for a fixed shape normalization. For a fixed $a_0>0$, even the longitudinal count $\#\{|U|\le a_0|\lambda|\}$ achieves consistency above the boundary. For an ideal mark the probability of this event has leading coefficient $2Aa_0^3/(3\ell Z_0)$ under flat and $[2Aa_0^3/3+2a_0B\kappa_*^2]/(\ell Z_0)$ under bent, multiplying $|\lambda|^3$. In Table~\ref{tab:power}, $\tau_{\rm obs}$ is $\tau$ from \eqref{eq:tau} for $(U,D)$ and $\tau/\E|D|^3$ for $U$ alone. The gain from $D$ is $\E|D|^3=2\sqrt{2/\pi}\simeq1.596$. Appendix~\ref{app:stats} derives the likelihood integral for the table.
\par\smallskip\noindent\begin{minipage}{\columnwidth}
\centering\small
\captionof{table}{Calibrated limiting performance for $p=1$, $\ell=4$, $\kappa_*=1$, $B=|h|=1$. A simple count uses the interval $|t|\le1$ of each reduced experiment. Values are limiting probability calculations.}\label{tab:power}
\begin{tabular}{@{}lrr@{}}\toprule
 & $(U,D)$ & $U$ alone\\\midrule
Exposure $\tau_{\rm obs}$&1.56018&0.97770\\
Poisson affinity &0.35341&0.52111\\
Optimal success &92.44\%&86.96\%\\
Simple count success&84.83\%&79.74\%\\\bottomrule
\end{tabular}
\end{minipage}\par

\section{Resolution and matched shapes}\label{sec:resolve}
Consider a detector that stores $D$ and the index of the known, centered grid interval $I_j=[(j-1/2)\eta,(j+1/2)\eta)$ containing the measured difference $U$. The physical bins of width $\ell$ selecting pairs are fixed throughout. This readout first forms the difference of the two positions, then rounds it. Independent position pixels or blur would define different experiments.

Every occupied fixed grid cell has positive null mass. For fixed $\eta>0$ the squared Hellinger distance for one ideal mark is asymptotic to a positive constant times $\lambda^4$. The detection threshold is $m^{-1/4}$. For a shrinking grid, $\eta=o(|\lambda|)$ recovers \eqref{eq:C}, while $|\lambda|=o(\eta)$ gives
\begin{align}
 H^2&\sim C_Q\lambda^4/\eta,\nonumber\\
 C_Q&=\frac{B^2\kappa_*^4\E D^4}{8\ell Z_0 A}
        \sum_{j\in\mathbb Z}\frac{1}{j^2+1/12}.
 \label{eq:grid}
\end{align}
Thus the boundary for $m^{-1/3}\ll\eta\ll1$ is $(\eta/m)^{1/4}$. At $m^{1/3}\eta\to c\in(0,\infty)$, integrate the limiting intensity in $z=m^{1/3}U$ over cells of width $c$, retaining $D$.

Two even shapes with equal positive variance and calibrations converging to the same $\kappa_*$ have the same cubic experiment. Appendix~\ref{app:stats} supplies a common reconstruction outside the critical window, so no standardized-mark test separates them at $\lambda\sim h m^{-1/3}$. For $p=1$ let $e=\sqrt5 P_2$ and $f=3P_4$, where $P_j$ are Legendre polynomials. Both have zero mean and unit variance. When the two calibrations are equal at each sample size, the squared Hellinger distance is asymptotic to a positive constant times $\lambda^4$ (Appendix~\ref{app:grid}). For ideal marks at $p=1$, $\ell=4$, $\kappa=1$ the coefficient is $0.0219648$. The cubic coefficient comparing $e$ with flat is $1.04012$. For the two physical models run with the same detector and quota, Proposition~\ref{prop:saddle} makes their finite calibrations interchangeable in the $m$-mark products. Thus $m^{-1/4}$ is also the physical shape threshold for this pair: with bin indices discarded, optimal equal-prior success tends to $1/2$ when $m\lambda^4\to0$ and to $1$ when $m\lambda^4\to\infty$, for $\lambda\to0$. This is not a lower bound for data retaining the two clocks.

\section{Scope and interpretation}\label{sec:scope}
The analysis uses exact quota postselection, exponential elongation and standardization at the observed bin. Growing $m$ by increasing detector size does not give a sample-cost estimate for acquiring many postselected images. The cubic law relies on a known, nonconstant even shape. A constant bend is a translation gauge, and an odd component can introduce a mixed term already in the local quadratic form. The upper and lower statistical bounds apply to the specified standardized marks. Full-image impossibility applies to the sign of an even bend by a separate exact symmetry.

The source-indexed historical build on the DRE13 input checked 134 modules with Lean 4.35.0-rc4: the earlier 101, then 15 and 18 additions. This is versioned evidence for the selected ingredients below, not a measure of coverage of the late manuscript or a new proof run.

Lean proves exact calibrated graph identification in Theorem~\ref{thm:inverse}, the optimal-success limits for ideal product marks below and above the cubic boundary in Theorem~\ref{thm:node}, and the stated Legendre moments. Its physical testing implication takes the two models' vanishing whole-vector total-variation errors as inputs. Its marked Janossy argument derives configuration total variation from growing-order factorial bounds and Poisson count moments. Appendix~\ref{app:transfer} supplies model-specific estimates and the stopped-product approximation. Empirical inverse consistency, the critical Poisson risk and power, and the finite-saddle comparison and the quartic readout and matched-shape laws use the analytic arguments in the paper.
\par\smallskip\noindent\begin{minipage}{\columnwidth}
\small\centering
\captionof{table}{Selected ingredients in the historical Lean extension. Identifiers refer to the source-indexed replay archive.}\label{tab:lean}
\begin{tabularx}{\columnwidth}{@{}p{.23\columnwidth}X@{}}\toprule
Modules & Statement and boundary\\\midrule
D36, D37 & Polynomial mirror contrast and convex increments attaining the graph edge. Recovering that edge from noisy marks is a separate step.\\
C24--C26, C28 & Scalar square-root bounds, rationalized node primitive and intensity rescaling. The critical Poisson experiment uses a separate analytic limit.\\
C27, E44 & Quadratic cell primitive and finite Hellinger contraction under aggregation. The shrinking-grid asymptotic also uses a limiting sum.\\
C30, E46, E50 & Calibration residual, product replacement budget, and risk consequences given per-mark expansion and TV error. The physical error is an input to these implications.\\\bottomrule
\end{tabularx}
\end{minipage}\par
\paragraph{AI contribution.} Mark Gladden is the attributed author. The AbPh research process used generative AI substantively to propose this problem, develop and critique mathematical arguments, write numerical checks, formalize selected results in Lean, and prepare the manuscript. The computations are theoretical and numerical. No experimental observations or independent referee assessment of the late-stage results are reported.

\appendix
\section{From a physical wedge to stopped marks}\label{app:transfer}
We give the physical reduction in four steps. It uses classical sine-concentration inputs at large bandwidth~\cite{slepian,bothner}. This derivation, including its growing-order estimates, specifies which process the testing bounds approximate.

\paragraph{Matched field and reservoir.}
For the sine concentration operator $K_c$ on $[-1,1]$, with kernel $\sin(c(v-v'))/[\pi(v-v')]$, let
\[
 \mathcal L(a)=\lim_{c\to\infty}-c^{-2}
 \log\det[I-(1-e^{-ac})K_c].
\]
Its derivative $l$ decreases continuously from $2/\pi$ to zero on $[0,2]$ and vanishes thereafter~\cite{bothner}. For the rectangular sea and the tapered window let $\sigma=x/(RT)$. The limiting negative log Laplace transform, divided by $TR^3$, and its derivative at the matched field are
\begin{align}
 \Psi(u)&=\frac{p}{\pi}\int_0^1 (r\sigma)^2\mathcal L(u/(r\sigma))\dd\sigma,\nonumber\\
 q=\Psi'(u)&=\frac{p}{\pi}\int_0^1 r\sigma\, l(u/(r\sigma))\dd\sigma .
 \label{eq:saddle}
\end{align}
The second expression decreases strictly through $q$ for $0<u<2r$. For the first, work on the vertically bandlimited space. Write $P_p$ for the horizontal band projector and $M(x)$ for vertical restriction to the wedge slice compressed to the vertical band. The nonzero concentration spectrum is that of $P_pMP_p$. For $\theta=1-e^{-Ru}$, scalar spectral Jensen on its eigenvectors bounds the trace of $-\log(I-\theta P_pMP_p)$ by the integral of the same vertical-slice cost times the diagonal density $p/\pi$. This gives the upper integral in \eqref{eq:saddle} after rescaling $x=RT\sigma$ and taking the fixed-slice sine limit. The enclosing maximum-height hard cost gives an integrable bound after division by $R^2$.

For the lower sum, fix a partition in $\sigma$ and a rescaled longitudinal half-length $U$. In each slice patch use disjoint inscribed rectangles of physical length $2RU$ and the minimum available halfheight. Inclusion and Fischer's determinant inequality bound the cost from below by the sum of their costs. At fixed $U$ the box limit follows by tensorizing the one-dimensional sine depth profiles. Let $R,T$ grow first, then let $U$ grow, and refine the partition last. The resulting lower sum gives the same integral. This is the direct rectangular-band slice argument, not an interchange of fixed-aspect and growing-aspect limits. The separately retained horizontal localization argument uses errors relative to the $e^{-O(R)}$ near-one leakage scale; an absolute operator error alone would not give the comparison.

For the bent band, for each $\delta_0>0$ and sufficiently large $R$, the rectangular bands with transverse widths $2(r\pm\delta_0)$ enclose it from either side. Count means at a fixed positive field are increasing in each compressed eigenvalue. The rectangular mean limits follow from differentiating the limiting concave pressure by fixed-field difference quotients. Their continuity in $r$ gives $u_R\to u$ by bracketing. In particular no equality of the two models' finite tilts is needed. Under the tilt the total count is a sum of independent Bernoulli variables with parameters $H\lambda_j/(1-\lambda_j+H\lambda_j)$ for eigenvalues $\lambda_j$ of the full window compression~\cite{hough}. Its variance $V$ obeys $V\le k$ at the matched field, and $|\partial_v\log V(v)|\le R$ for any test field $v$. The change in the mean across $u\pm\varepsilon$ is of order $TR^2$ for fixed small $\varepsilon$, and the derivative is $-RV(v)$. Thus $V(u_R)\ge c_\varepsilon TR e^{-2\varepsilon R}$ for large $R$, and $\log V(u_R)/R\to\gamma$.

\paragraph{Local tilted slab.}
In the infinite slab of halfwidth $s$, let $\lambda_j(rs)$ and $\psi_j(y)$ be transverse concentration eigenvalues and real, interval-normalized modes. Write $q_j=H\lambda_j/(1-\lambda_j+H\lambda_j)$. Fourier decomposition in $x$ gives the exact slab kernel at two points inside the strip,
\begin{equation}
 \frac{p}{\pi}\Phi_g(\Delta x,\Delta y/\sqrt R)
         \sum_{j\ge0} q_j\psi_j(y_1)\psi_j(y_2).
 \label{eq:slab}
\end{equation}
On $s=b+O(\log R)$, the fixed-index sine asymptotics give
\[
 q_0=\frac{H e^{2rs}}{4\sqrt{\pi rs}}\,[1+O(R^{-1})],\qquad
 \frac{\sum_{j\ge1}q_j}{q_0}=O(R^{-1}).
\]
For the tail beyond fixed index, use the monotone spectral defects and the $O(rs)$ trace bound after taking enough fixed-index terms. The rescaled ground mode differs in $L^2$ from $\pi^{-1/4}e^{-Y^2/2}$ by $O(R^{-1})$. For example, cut this oscillator Gaussian off within $|Y|\le\sqrt{rs}/2$ and apply the prolate angular operator $-\partial_Y[(1-Y^2/(rs))\partial_Y]+Y^2$. Its residual at energy 1 is $O(1/(rs))$, and the gap to the next angular eigenvalue stays positive. This controls the normalized projection error with a fixed sign choice.

Put $t_0=p\ell/\pi$. Half the two-point determinant in a bin contributes, to absolute $L^1$ error $O(t_0^2q_0^2/R)$, the measure
\begin{equation}
 (t_0^2q_0^2/2)N_g(U,\kappa_sD)\dd\nu .
 \label{eq:pairmass}
\end{equation}
For equal modes the loss factor is precisely $N_g$. For two distinct modes, write $f_1=\psi_i(y_1)\psi_j(y_2)$, $f_2=\psi_j(y_1)\psi_i(y_2)$. The integrated contribution is controlled by $0\le f_1^2+f_2^2-2|\Phi_g|^2 f_1 f_2\le2(f_1^2+f_2^2)$. Summing with $q_iq_j$ bounds all excited contributions. This obtains integrated precision through the zeros of the limiting density, where a pointwise relative approximation need not hold.

\paragraph{Transfer through the finite taper.}
Let the horizontal padding be $\delta=R^{-3}$, the halfwidth collar $\Delta=R^{-2}$. A horizontal, bandlimited cutoff $0\le\chi\le1$ is at least $1-e_0$ on the bin and at most $e_0$ outside the collar of physical length $O(T\Delta)$, with $e_0\le C e^{-c_1\delta T\Delta}$. One constructs it by convolving an enlarged indicator with a normalized high even power of a sinc, choosing bandwidth $\delta$ and power of order $\delta T\Delta$. The bounding slabs have $s\pm\Delta$, $p\pm\delta$ and $r\pm\operatorname{Lip}(g)\delta/\sqrt R$, extending $g$ constantly beyond each endpoint. This last padding accommodates the change in center height caused by horizontal frequency localization.

For an evaluation tuple let $D_\chi$ be the diagonal of its cutoff values. The squared norm of a bandlimited test function is weighted by $H$ on the window and 1 outside. Multiplication by $\chi$ changes the comparison norm by at most a factor $Q=1+e_0^2/H$. Taking dual evaluation norms gives the upper bound $D_\chi K_W D_\chi\preceq QK_+$ for every tuple in the true wedge bin, which lies in the upper slab locally. For tuples in the inscribed rectangle it gives the lower bound $D_\chi K_- D_\chi\preceq QK_W$. Here $K_W$ is the tilted physical kernel and $K_\pm$ the two comparison kernels. Determinants of positive two-point evaluation matrices inherit the order. For nonnegative mark tests, extend the upper integral to the enclosing rectangle and restrict the lower one to the inscribed rectangle, using the same physical coordinates. The perturbation of $rs$ is $O(R^{-2})$ on the strip, the change in the horizontal phase average is $O(\delta)$ by endpoint mass, and $|\kappa_s-\kappa_{s'}|\,\|g\|_\infty |D|$ controls the Gaussian-integrated phase error. The Gaussian-mode comparison gives the same $O(t_0^2q_0^2/R)$ bound as in \eqref{eq:pairmass}. A change of $s$ by $O(\log R)$ costs $O(\log R/R)$ per normalized mark. These estimates are uniform for bounded amplitudes and a fixed bounded Lipschitz profile. A common sup norm and Lipschitz bound give the same frequency collars, prolate and trace constants. The fixed rectangular width pads above bracket every matched mean, so the same risk-relevant variance exponent holds. On a compact subinterval away from $U=0$ and for sufficiently small $|D|$, the flat numerator has a positive lower bound that survives the perturbation uniformly for bounded $\kappa$ and $\|g\|_\infty$; hence the normalizers have a common positive lower bound. Separately the same argument applies to a second fixed profile or to flat.

The unordered mass per bin is consequently $t_0^2 H^2 e^{4rs}Z_g(\kappa_s)/(32\pi rs)$ to relative $O(R^{-1})$ on the front strip. There are $T/\ell$ bins per unit halfwidth. Endpoint integration gives cumulative mass $TH^2 e^{4rv} A_g(v)(1+o(1))$ near $d_0+O(\log\log R)$. The relative variation of $Z_g(\kappa_s)$ on unit intervals there is $O(1/R)$. A diagonal upper bound from the same padded slab makes the contribution of $s<b-C_0\log R$ vanish for sufficiently large $C_0$, including the tip where only the upper comparison is used. Substituting \eqref{eq:clock} gives the mean $e^z$.

\begin{proposition}[Finite-saddle comparison]\label{prop:saddle}
Use the same $p,r,R,T,k$ in \eqref{eq:setup}--\eqref{eq:regime} for two band centers $g_1,g_2$ with bounded sup norms and Lipschitz constants, uniformly in $R$. Write $u_i$ for their exact matched fields and $\kappa_i$ for their respective $\kappa_b$. Then
\[
 |u_1-u_2|+|\kappa_1-\kappa_2|
 \ \le\ \exp[-\gamma R/4+o(R)] .
\]
This is a relative estimate between the two models, not a rate of approach of either field to $u$.
\end{proposition}

\begin{proof}
At a common test field $v$ in a compact subinterval of $(0,\infty)$, put $H=e^{-Rv}$. Denote the tilted wedge mean by $M_g(v)$. For the transverse sine compression define
\[
 F_H(c)=\sum_j\frac{H\lambda_j(c)}{1-(1-H)\lambda_j(c)}.
\]
It is nondecreasing by frequency inclusion and min--max, and $0\le F_H(c)\le\sum_j\lambda_j(c)=2c/\pi$. For a whole slab of halfwidth $s$ and horizontal and vertical frequency halfwidths $p',r'$, integration of its tilted diagonal over $y$ gives $(p'/\pi)F_H(r's)$, independently of the band center: the transverse fiber phases cancel on the diagonal. No ground-mode approximation is used.

Fix a slice $x_0=Ts$ and take $\delta=\Delta=T^{-1/4}$. A horizontal cutoff $\chi$ of Fourier radius $\delta$ has $\chi(x_0)=1$, $|\chi|\le1$ and $|\chi|\le\epsilon$ outside $|x-x_0|\le T\Delta$, where $\epsilon\le e^{-c\sqrt T}$. Indeed take $\sinc(\delta(x-x_0)/n)^n$ with even $n$ between $\delta T\Delta/4$ and $\delta T\Delta/2$. Put $p_\pm=p\pm\delta$, $r_\pm=r\pm L\delta/\sqrt R$, with $L$ a common Lipschitz bound. After constant endpoint extension of $g$, multiplication by $\chi$ sends functions with band $(p,r,g)$ into $(p_+,r_+,g)$, and functions with band $(p_-,r_-,g)$ into $(p,r,g)$.

For a window $E$, write $\|h\|_{E,H}^2=H\int_E|h|^2+\int_{E^c}|h|^2$. At an interior point $z$, the tilted diagonal is $H\sup_{h\ne0}|h(z)|^2/\|h\|_{E,H}^2$ on the relevant band. Indeed, with $B$ the restriction from that bandlimited space to $E$, the tilted compression is $HB[I-(1-H)B^*B]^{-1}B^*$. Locally the wedge lies in the slab of halfwidth $s+\Delta$. Hence the upper slab norm of $\chi h$ is at most $\sqrt Q\|h\|_{W,H}$, where $Q=1+\epsilon^2/H$: a conflicting window weight can occur only outside the collar. For $\Delta\le s\le R-\Delta$, the slab of halfwidth $s-\Delta$ lies locally in the wedge, giving the reverse comparison from the smaller band by the same argument. Since $\chi(x_0)=1$, the dual inequalities hold on the common slice at the specified points. Extend the upper diagonal integral to its entire slab, and restrict the lower integral to its entire inscribed slab. With $x=Ts$ this gives
\begin{gather*}
 \frac{T p_-}{\pi Q}\int_\Delta^{R-\Delta}
       F_H(r_-(s-\Delta))\dd s
       \le M_g(v)\\
       \le \frac{T p_+ Q}{\pi}\int_0^R
       F_H(r_+(s+\Delta))\dd s .
\end{gather*}
The end collars are omitted only on the lower side. Compare both bounds with $J(v)=(Tp/\pi)\int_0^R F_H(rs)\dd s$. Changing variable to the argument of $F_H$ shifts the integration endpoints by $O(\Delta+R|r_\pm-r|)$ and the Jacobian by $O(|r_\pm-r|)$. The trace bound $F_H=O(R)$ throughout, the change of $p$, and $Q-1=O(e^{-c'\sqrt T})$ give, uniformly in $v$,
\[
 |M_g(v)-J(v)|\le C R^2 T^{3/4}.
\]
This avoids differentiating any near-one eigenvalue.

At $v=u_1$, let $E=|M_{g_2}(u_1)-k|\le 2CR^2T^{3/4}$. The reservoir estimate above gives $V_2(u_2)=\exp[\gamma R+o(R)]$. Integrate $-M_{g_2}'=RV_2$ from the matched field $u_2$, using $V_2(v)\ge V_2(u_2)e^{-R|v-u_2|}$. It follows that
\[
 1-e^{-R|u_1-u_2|}\le E/V_2(u_2)
 \le \exp[-\gamma R/4+o(R)] .
\]
Finally $\kappa_i^2=(2u_i-R^{-1}\log T)/(4r^2)$ and $\kappa_i\to\kappa_*>0$. This proves the claim.
\end{proof}

\paragraph{Exact quota and stopping.}
Work up to the complete bin below $s_+=d_0+\log(2m)/(4r)$. Its total tilted pair factorial mass is $\Lambda=(2+o(1))m$. Write $\mu_i$ for the tilted one-particle trace of bin $i$ in the retained strip, $\mu_*=\max\mu_i$, and $K_S$ for the restriction to that strip. The slab diagonal estimates give, for some fixed $C_2$,
\[
 \mu_*\le R^{C_2}/\sqrt T,\quad
 \sum\mu_i\le R^{C_2}\sqrt T,\quad \sum\mu_i^2\le R^{C_2}.
\]
Compare the marked factorial measures of exact-two hits with those of a Poisson measure whose intensity at each discrete bin is its actual tilted factorial pair measure. At factorial order $n$, subtract the product of the $2\times2$ diagonal block determinants from the $2n$-point Gram determinant. Each remaining permutation has at least two crossing factors. After normalization by the square roots of the diagonal entries, every factor has modulus at most one. Two crossing factors are bounded by half the sum of their squared moduli. Summing over distinct bins, the integrated absolute crossing error for $n\ge2$ is bounded by
\[
 (2n)!\,(2n)^2(1+\textstyle\sum\mu_i^2)^{n-2}\,
           \mu_*^2\operatorname{Tr}K_S^2 .
\]
Here $\operatorname{Tr}K_S^2\le\sum\mu_i$. Hadamard's inequality bounds errors from one triple by a factor $O(n\sum\mu_i^3)(1+\sum\mu_i^2)^{n-1}$. A repeated bin in the Poisson comparison costs at most $n^2\mu_*^2(1+\Lambda)^{n-1}$. These estimates decay as $\exp[-(\log T)/2+O(n\log R+n\log(n+1))]$ or faster.

Under the exact quota, the integrand for $t$ pinned points is multiplied by the reduced Palm probability of $N(W)=k-t$ divided by the original tilted probability of $N(W)=k$. Apply this ratio to each nonnegative factorial integral before forming signed errors or using Bonferroni. The bounds below are uniform over pinned tuples of nonzero Gram determinant; zero-density tuples contribute zero. The Palm kernel $K'$ is obtained from the tilted compression $K$ by Schur complement at up to $t=2n+1$ pinned points~\cite{shirai}. Thus $E=K-K'$ is a positive contraction of rank at most $t$. The mean drops by $\operatorname{Tr}E\le t$. The original minus Palm variance is $\operatorname{Tr}[E(I-K-K')]$, bounded in absolute value by $\operatorname{Tr}E$.

For the Palm Bernoulli sum, $v\ge V-t$. Fourier inversion at scaled frequency $w/\sqrt v$ gives probability $(2\pi v)^{-1/2}[1+O((1+t+R)^5/\sqrt v)]$ at any integer within $2t$ of its mean. On $|w|\le R$ the centered log characteristic function is $-w^2/2+O(|w|^3/\sqrt v)$ and the displacement adds a phase of size $O(tR/\sqrt v)$. Integrating these errors against the Gaussian gives the relative bound. On $R<|w|\le\pi\sqrt v$, the modulus $e^{-2v\sin^2(w/(2\sqrt v))}$ is bounded by $e^{-2w^2/\pi^2}$. Divide by the tilted exact-mean mass. Since $\log V/R\to\gamma$, the factorial-measure errors are exponentially small uniformly for $n\le100m$, including under bounded mark tests.

The two-point Palm comparison bounds the discarded early hits under the quota by $(1+o(1))$ times the vanishing tilted early factorial pair mass. For Janossy counts $j\le16m$, truncate the inclusion--exclusion for no additional hit at $L_0=64m$ extra factors. The remainder uses factorial orders through $j+L_0+1\le80m+1\le100m$. After division by $j!$, the total two-sided remainder for the Poisson substitution is at most $2 e^\Lambda\Lambda^{L_0+1}/(L_0+1)!+o(1)$. The count tail is bounded by its next factorial moment divided by its factorial. Both errors vanish since $\Lambda\le3m$ eventually. The Poisson strip contains at least $m$ hits with high probability, and duplicate indices disappear. Replacing all marks by $M_{g,\kappa_b}$ costs $O(m\log R/R)=o(1)$. Sorting and stopping preserve the total variation comparison.

On any fixed bounded $z$-interval the bin spacing is $\Delta z=4r\ell/T$. Equations~\eqref{eq:pairmass} and \eqref{eq:clock} give intensity $(1+o(1))e^z\Delta z$ per bin, uniformly there. The Poisson Laplace functional converges by Riemann sums and $M_{g,\kappa_b}\to M_{g,\kappa_*}$, giving the weak marked limit in Theorem~\ref{thm:front}.

\section{The exclusion node and its likelihood}\label{app:stats}
For independent $P,P'$ let $\Delta e=e(P)-e(P')$. Evenness makes the probability law invariant under $(\Delta P,\Delta e)\mapsto(-\Delta P,\Delta e)$. Thus the numerator for $g=\lambda e$ is $n(a,b)=1-\E\cos(a\Delta P)\cos(b\Delta e)$, with $b=\lambda\kappa D$ here. We have $n_0(a):=n(a,0)\ge c a^2$ on $[-\ell,\ell]$, $|n(a,b)-n_0(a)|\le C_1 b^2$ and
\[
 n(a,b)=Aa^2+Bb^2+O((|a|+|b|)^4).
\]
Changing the square-root normalizer from $Z_\lambda^{-1/2}$ to $Z_0^{-1/2}$ costs $O(\lambda^2)$ in $L^2$. Set $a=|\lambda|z$. The squared unnormalized root difference divided by $\lambda^2$ is bounded by $C_2\min(d^2,d^4/z^2)$, integrable in $\dd z\,\ph(d)\dd d$. Dominated convergence and the identity
\[
 \int_{\R}(\sqrt{x^2+c^2}-|x|)^2\dd x=\tfrac43 |c|^3
\]
give \eqref{eq:C}, including the factor $1/2$ from the Hellinger convention. The identity follows by $x=|c|\sinh t$ for $x>0$. Tensorization raises the affinity $1-H^2$ to the $m$th power. For normalized laws of affinity $a$, $1-a\le\TV\le\sqrt{1-a^2}$, and optimum equal-prior success is $(1+\TV)/2$. The per-model physical replacement errors vanish, yielding the two threshold limits.

At the critical scaling put $z=m^{1/3}U$ and $d=D$. On each $|z|\le K$, the two rescaled intensity measures for all $m$ draws converge in $L^1$ to
\begin{equation}
 \frac{Az^2+j h^2B\kappa_*^2d^2}{\ell Z_0}\,
                  \dd z\,\ph(d)\dd d,\qquad j=0,1 .
 \label{eq:crit}
\end{equation}
The dominating function on the strip is $C_K(1+d^2)$. The hit probability per draw is $O(1/m)$, so the binomial window converges in TV to its finite Poisson restriction. Outside $|z|\le K$, replacing the alternative's conditional outer draws by the null's costs $O(h^4/K)+o(1)$ in squared product Hellinger distance. Indeed $|\sqrt{n}-\sqrt{n_0}|^2\le C\lambda^4 d^4/a^2$, and normalizer effects cost $O(m\lambda^4)$. Conditional renormalization is bounded by the same order by the reverse triangle inequality for square-root norms. Given the inside count, generate the remaining draws from that common outer distribution and randomly permute. This reverse simulation and the same Poisson tail estimate imply convergence of binary risks as $K\to\infty$. The argument works jointly for finitely many variance-matched alternatives. Point-process convergence restricted to compact sets alone would not establish this claim.

Changing $z=|d|x$ in \eqref{eq:crit} factors the intensity into $(Ax^2+j h^2B\kappa_*^2)\dd x/(\ell Z_0)$ and $|d|^3\ph(d)\dd d$. Conditional on $x$, the remaining mark law is identical under both hypotheses. The event $d=0$ has probability zero. Rescaling $x$ gives \eqref{eq:tau}. Integrating out $d$ \emph{first} instead uses $\E D^2=1$ and loses the factor $\E|D|^3$ in exposure. Both Poisson measures on the line have infinite total intensity but are locally finite. Their intensities are mutually absolutely continuous (the point $t=0$ has zero intensity measure), and the squared-root difference is integrable. The Poisson likelihood and affinity results for sigma-finite intensities therefore apply~\cite[Theorems~4.4, 5.3, and 5.5]{leskela}. The squared-root tail integral tends to zero, so the finite-strip likelihoods extended by the common null outside converge in square-root $L^2$ and in $L^1$ for the likelihoods.

For $L_1$ the alternative-to-null likelihood ratio,
\begin{align}
 \log\E_0 L_1^s&=\tau J(s),\quad 0<\Re s<1,\nonumber\\
 J(s)&=\tfrac43s(s-1)\sqrt\pi\,\frac{\Gamma(3/2-s)}{\Gamma(2-s)} .
 \label{eq:mellin}
\end{align}
The compensated Poisson integral for $J$ has integrand $t^2[(1+t^{-2})^s-1]-s$. Use $1+c/t^2$ in the power and $-sc$ in the compensation. The resulting integral scales as $c^{3/2}$. Twice differentiating in $c$ gives $s(s-1)c^{-1/2}\operatorname{Beta}(3/2-s,1/2)$, proving \eqref{eq:mellin}. In particular $J(1/2)=-2/3$ recovers the critical product affinity $e^{-C|h|^3}$. Fourier inversion of $\sqrt{L_1}\exp(-|\log L_1|/2)=\min(1,L_1)$ gives optimal success
\begin{equation}
 1-\frac{1}{2\pi}\int_0^\infty
 \frac{\Re\exp[\tau J(1/2+\iu y)]}{y^2+1/4}\dd y .
 \label{eq:power}
\end{equation}
Absolute convergence follows from $|\E_0 L_1^{1/2+\iu y}|\le \E_0\sqrt{L_1}$. Insert each exposure $\tau_{\rm obs}$ from Table~\ref{tab:power} into \eqref{eq:power}. The simple count uses $|t|\le1$, giving Poisson means $2\tau_{\rm obs}/3$ and $8\tau_{\rm obs}/3$. The optimum count-only decision chooses bent at three or more points for the marked example and two or more for the horizontal example.

\section{Cell averaging and shape comparison}\label{app:grid}
Write $B_e(a)=\E[(\Delta e)^2\cos(a\Delta P)]/2$. For an occupied cell let $a_j=\int_{I_j}L n_0$, $b_j=\int_{I_j} L B_e$, $b_\Sigma=\sum_j b_j$. Relative to counting measure times $\ph(d)\dd d$, the null cell density is $a_j/Z_0$, and its coefficient of $\lambda^2$ is
\[
 G_j(d)=\kappa^2[d^2 b_j/Z_0-a_j b_\Sigma/Z_0^2].
\]
For a fixed grid the root expansion gives the quartic coefficient $\tfrac18\sum_j\int G_j^2/(a_j/Z_0)\,\ph(d)\dd d$. It is positive since $b_\Sigma=\E[(\Delta e)^2\sinc^2(\ell\Delta P/2)]/2>0$. The sinc zeros form a null set and $e$ is nonconstant. Even one coarse cell can retain information in its transverse marginal.

For $\eta/|\lambda|\to0$, averaging on cells in the local coordinate $a/|\lambda|$ preserves the square-root integral on compact sets. Hellinger contraction and its ideal tail bound complete the argument. If $|\lambda|/\eta\to0$ and $\eta\to0$, then for fixed $j$,
\[
 a_j\sim A\eta^3(j^2+1/12)/\ell,\qquad b_j\sim B\eta/\ell .
\]
For $l_j=\int_{I_j}L$, we have $a_j\ge c\eta^2(1+j^2)l_j$ on occupied cells. For $j=0$ this is the integrated quadratic bound. Other cells are separated from zero. The cell perturbation is bounded by $C\lambda^2(1+d^2)l_j$ and $l_j\le\eta/\ell$. The contributions to $\eta H^2/\lambda^4$ are dominated by $C(1+d^4)/(1+j^2)$, also for clipped end cells. Summing the limits gives \eqref{eq:grid}. At finite critical grid spacing the same inside/outside reconstruction as for \eqref{eq:crit} applies after aggregating whole cells.

For two centered even shapes of equal positive variance at common $\kappa$, set $\Delta b=B_e-B_f$ and $\bar b=\int L\Delta b$. The shape contrast has the expansion
\begin{align}
 H^2(f_{\lambda,e},f_{\lambda,f})&=\frac{\lambda^4}{8}
       \int \frac{S(a,d)^2}{n_0(a)/Z_0}\dd\nu_\Delta+o(\lambda^4),\nonumber\\
 S(a,d)&=\kappa^2[d^2\Delta b(a)/Z_0-n_0(a)\bar b/Z_0^2] .
 \label{eq:scores}
\end{align}
Here $\Delta b(0)=0$ and analyticity and evenness give $\Delta b(a)=O(a^2)$. Near the node, each numerator is bounded below by $c(a^2+(\lambda\kappa d)^2)$. Its difference from the other's is $O((\lambda\kappa d)^2a^2+(\lambda\kappa d)^4)$. The normalized square-root difference divided by $\lambda^2$ is thus bounded by $C(1+d^2)\sqrt{a^2+(\lambda\kappa d)^2}$ there. Away from this region the denominator is bounded below for small $|\lambda\kappa d|$, and the Gaussian tail for large $|\lambda\kappa d|$ is exponentially small. This justifies the integration for \eqref{eq:scores}. When $\Delta b\not\equiv0$, varying $d$ gives a positive coefficient and the distance is asymptotic to its quartic term. For the normalized Legendre pair, orthogonality gives $\E[P^2e^2]-\E[P^2f^2]=11/21-39/77=4/231$. Expanding $B_e-B_f$ yields $-(2/231)a^2+O(a^4)$. A bounded test supported off zero with nonzero integral against $S$ separates the two shapes when $m\lambda^4\to\infty$, also when their physical calibrations merely converge to the common limit. When the two physical models use the same $R,T,k$, Proposition~\ref{prop:saddle} gives more than a common limit. For one fixed shape, \eqref{eq:mark} and $|e^{\iu x}-e^{\iu y}|\le |x-y|$ bound the $L^1$ change of its numerator by $C|\lambda|\,|\kappa_1-\kappa_2|\E|D|$. Its normalizer is bounded away from zero, so the product TV cost is $O(m|\lambda|\,|\kappa_1-\kappa_2|)=o(1)$. At the resulting common finite $\kappa_1\to\kappa_*$, the domination for \eqref{eq:scores} holds on a compact neighborhood of $\kappa_*$. Product affinity therefore tends to one when $m\lambda^4\to0$, and to zero when $m\lambda^4\to\infty$ and $\Delta b\not\equiv0$. Adding the two whole-vector TV errors of Theorem~\ref{thm:front} after dropping indices gives the stated physical limits. A common limiting calibration alone does not give this quartic converse for arbitrarily prescribed calibration sequences.

\clearpage
\balance
\begingroup
\interlinepenalty=10000
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}